\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E56}
\definecolor{accent}{HTML}{006568}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={A strict gap above the information bound for binary heap construction},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{\bfseries\color{ink}A strict gap above the information bound\\for binary heap construction}
\author{Christopher D. Long}
\date{December 8, 2026}

\begin{document}
\maketitle
\begin{abstract}
How many comparisons are necessary on average to build a binary heap?
Counting heaps gives a lower bound of $\gamma=1.3644364843\ldots$ comparisons
per key. We show that the optimal limiting mean exceeds $\gamma$ by a
positive constant, answering the average-case part of a question of
McDiarmid and Reed. The proof allows arbitrary comparison trees, storage
and choice of output heap. Near equality in the counting bound would force
many comparisons between previously untouched keys. Their winners cannot
all be accommodated in a nearly uniform heap at negligible information
cost. We first prove strictness without numerical computation. A separate
computer-assisted argument gives a gap of at least $0.00449$ comparisons
per key, with finite integer checks specified in the paper.
\end{abstract}

\section{The question and the bounds}
A heap is a complete binary tree, filled from the left on its last level,
with every parent larger than each child. A builder receives $n$ distinct
keys in uniform random order. Each internal node of its decision tree
compares two distinct keys. Each terminal node specifies a permutation of the keys
that must be a heap for every input reaching it. There is no restriction
on the memory used or the order of the comparisons. Denote the minimum
expected number of comparisons by $C(n)$. Only the construction phase
is counted. A randomized builder correct with probability one cannot
improve the minimum, by fixing its randomness and using finiteness of
the set of input orders.

Write $\lg=\log_2$ and reserve $\ln$ for natural logarithms. For each
position $v$ let $s_v$ be its subtree size, including $v$. Define
\[
 L_n=\sum_v\lg s_v,\qquad
 \gamma=\sum_{j\ge1}2^{-j}\lg(2^j-1).
\]
Among the $n!$ orders, $n!/\prod_v s_v$ satisfy heap order in fixed
positions. Indeed the maximum must be at the root and the two remaining
suborders are independently uniform given their sets of keys. Thus no
terminal node has probability greater than $2^{-L_n}$. On perfect trees
with $n=2^k-1$, there are $2^{k-j}$ subtrees of size $2^j-1$, so
$L_n/n\to\gamma$.

\begin{theorem}\label{thm:main}
The limit $a=\lim_{n\to\infty}C(n)/n$ exists and $a>\gamma$.
More precisely, a computer-assisted bound is
\[
 a\ge\gamma+0.00449>1.3689264843.
\]
\end{theorem}

Gonnet and Munro \cite[Theorem~4, p.~968]{GM} proved the counting bound.
The constant in their theorem is $1.3644\ldots$, although the abstract
on p.~964 prints $1.37\ldots$. McDiarmid and Reed \cite[\S6, p.~365]{MR}
asked in Question~1 whether one can improve the information bound for
the average or the worst case. They also conjectured optimality of their
own builder. Theorem~\ref{thm:main} concerns the average branch of the
lower-bound question. It leaves the optimal constant undetermined.

Li and Reed \cite[abstract and \S\S4--5]{LR} report a worst-case bound
of about $1.37n$ using an adversary. Their computational supplement \cite{supp} also specifies the worst case. Table~1 of Edelkamp, Elmasry and
Katajainen \cite{EEK} lists approximately $1.37n$ in both columns for
Li and Reed. The adversary chooses outcomes, whereas in our problem
their probabilities are fixed by the input law and the preceding
comparisons. We found no derivation of that average-case entry in
\cite{LR,supp}. Our estimate falls short of $1.37$.

The next section reduces the problem to perfect sizes. Sections
\ref{sec:budget} and \ref{sec:analytic} give the analytic proof.
Sections \ref{sec:numeric}--\ref{sec:leaves} prove the explicit estimate
using the finite inequalities in Appendix~\ref{sec:cert}. The numerical
part uses the notation of Section~\ref{sec:analytic} but none of its estimates.

\section{Passing between perfect and arbitrary sizes}\label{sec:limit}

Joining two heaps below a new key by a downward sift
\cite{Floyd} costs at most twice the height in edges. At each step
compare the children if needed and move the larger up if it exceeds
the displaced key. Hence
\[
 C(2^{k+1}-1)\le 2C(2^k-1)+2k,\qquad
 U_k=\frac{C(2^k-1)+2(k+1)}{2^k}
\]
satisfies $U_{k+1}\le U_k$. Let $a$ be its limit, also the limit of
$C(n)/n$ along perfect sizes.

For the upper transfer, as in the discussion at the end of
\cite[\S1]{LR}, remove the root of each nonperfect subtree recursively.
At most one child at each step is nonperfect. This leaves $O(\log n)$
perfect pieces and $O(\log n)$ removed keys. Build the pieces on
predetermined blocks and sift the removed keys from the bottom up,
at total extra cost $O(\log^2 n)$. For fixed $\epsilon>0$, pieces above
a fixed size cost at most $a+\epsilon$ per key in expectation. Smaller
pieces cost $O_\epsilon(\log n)$ in all. This gives $\limsup C(n)/n\le a$.

For the converse, fix $m$. The same cuts on an $m$-key heap leave $r$
removed keys and $p\le r+1$ pieces of sizes $s_j=2^{k_j}-1$ with
$\sum_j s_j=m-r$. In a perfect target of size $N=2^k-1$, first run the
optimal $m$-key builder on each of $t=\lfloor (N+1)/(m+1)\rfloor$
disjoint blocks. Keep all their perfect pieces intact. They fit as
subtrees reaching the bottom level since
\[
 t\sum_j2^{k_j}=t(m-r+p)\le 2^k.
\]
Indeed a piece needs $2^{k_j-1}$ bottom leaves. Place the intervals in
order of decreasing length, so each starting offset is a multiple of its
length. Fill vacant positions with the remaining keys and sift at just
these positions in bottom-up order. The sum of heights in a perfect
tree of size $2^k-1$ is $2^k-1-k$, by summing the counts at height at
least $i$ over $i\ge1$. Therefore
\[
 C(N)\le t C(m)+2\left[N-k-t\sum_j(s_j-k_j)\right].
\]
Divide by $N$ and let $k\to\infty$. We get
$a(m+1)\le C(m)+2(1+r+\sum_j k_j)=C(m)+O(\log^2(m+1))$.
This proves the limit assertion.

\section{Where information is lost}\label{sec:budget}

Use independent uniform labels in $(0,1)$ for the input keys. Their
relative order is the input permutation. Work on a perfect tree of
height $h\ge1$ with $n=2^{h+1}-1$. Let $Q$ denote the law of independent
uniform labels conditioned to be a heap in the output positions. Under
$Q$ a subtree of size $s$ below a parent of label $z$ has root density
$s x^{s-1}/z^s$ on $(0,z)$. Conditional on that root, the child heaps
are independent, each scaled by the root label. This follows by
conditioning on the maximum, since the remaining order constraints
are internal to the two children. In particular
\begin{equation}\label{eq:ratio}
 X_v=\prod_{w\preceq v}R_w,\qquad
 Q(R_w\le x)=x^{s_w}\quad(0\le x\le1),
\end{equation}
with independent ratios and the product including $v$ and all its
ancestors. The fictitious parent of the root has value one.

Let $T$ be the terminal transcript, $N$ the number of queries and
$P_T$ the conditional law of the output labels given $T$. At a query
let $p$ be the conditional probability of its first answer and
$H(p)=-p\ln p-(1-p)\ln(1-p)$, with $0\ln0=0$. With relative entropy
$D(P\Vert Q)=\int\ln(\mathrm dP/\mathrm dQ)\dd P$ in nats, put
\[
 B=\frac1n\E\sum_{\rm queries}(\ln2-H(p)),\qquad
 K=\frac1n\E_T D(P_T\Vert Q).
\]
Both quantities are nonnegative, and
\begin{equation}\label{eq:budget}
 B+K=\frac{\ln2}{n}\bigl(\E N-L_n\bigr).
\end{equation}
Indeed, for a transcript of probability $p_t>0$ the output permutation
is fixed and its image region lies inside the heap region. The two
laws are uniform on their respective regions, so the likelihood ratio
on the smaller region is $2^{-L_n}/p_t$. The expected sum of answer
entropies is $\E[-\ln p_T]$, by factoring each path probability. This
proves \eqref{eq:budget} and recovers the counting bound.

For background on relative entropy see \cite[\S\S2.5--2.6 and 8.6]{CT}. We use the variational inequality in the following form \cite[\S4.3]{PW}. For $D(P\Vert Q)<\infty$ and $W\ge0$
positive $P$-almost surely, with $0<\E_Q W<\infty$,
\begin{equation}\label{eq:tilt}
 D(P\Vert Q)\ge \E_P\ln W-\ln\E_Q W.
\end{equation}
This is nonnegativity of divergence to the law with density
$W/\E_Q W$ relative to $Q$, which follows from Jensen's inequality.
Factoring densities gives the chain rule for conditioning. In
particular, if a reference conditional law is a product, the
conditional divergence dominates the sum of the marginal divergences.
The difference is divergence to the product of the actual marginals.
For an event with probabilities $p,q$, grouping the event and its
complement gives a lower bound by binary divergence, which is at
least $2(p-q)^2$ by its second derivative $1/[p(1-p)]\ge4$ in $p$
and continuity at the endpoints.

\subsection{First comparisons}
Call a key \emph{fresh} until it is first compared. A fresh pair
consists of two fresh keys at a query. Write $A$ for the expected
number of such queries divided by $n$. They use disjoint keys.
After each answer let $V$ be the sum, over input keys, of the
absolute deviations of their conditional means from $1/2$. Its
terminal value is $V_*$. For each key the conditional mean is a
martingale, so the expected change of its contribution given the
past is nonnegative.

\begin{lemma}\label{lem:V}
For every builder on $n>1$ keys,
\[
 \frac{\E V_*}{n}\ge\frac14-\frac A6-\frac14\sqrt{2B(1-2A)}.
\]
\end{lemma}
\begin{proof}
A fresh pair gains $1/3$ since the conditional means become $2/3$
and $1/3$. Suppose a fresh $X$ is compared with an old $Y$ of
conditional mean $1/2+\delta$ and variance $v$. Given the past, $X$
is independent of $Y$. Its expected new contribution is
\[
 2\E[(X-1/2)\one_{X>Y}]=\E[Y(1-Y)]=1/4-\delta^2-v.
\]
The equality follows by integrating over $X$ and using its zero
centered mean. The expected new contribution of $Y$ is at least
$|\delta|$, and also at least
$\E[(Y-1/2)(2\one_{Y>X}-1)]=2v+2\delta^2$ by choosing the sign
according to the outcome. Average these bounds and subtract its old
contribution. The combined gain is at least $1/4-|\delta|/2$, with
$2|\delta|=|2p-1|$.

An untouched key could have any rank, impossible for a fixed position
in a heap with more than one key. Thus the expected number of queries
with one fresh key is $n(1-2A)$. Apply Cauchy--Schwarz over these
nodes weighted by their reach probabilities, using
$(2p-1)^2\le2(\ln2-H(p))$. Adding the fresh-pair gains gives the result.
\end{proof}

\section{An analytic proof of a strict gap}\label{sec:analytic}

We work under the actual output law, averaging over $T$ unless a
conditional law is specified. A \emph{cherry} is a vertex with two leaf
children. There are $(n+1)/4$ cherries for $h\ge1$. Three observations
suffice. First, a nearly uniform heap leaves uncertainty about many
leaf labels. Second, relatively few fresh-pair winners can be leaves
when $K$ is small. Third, unusually small labels are scarcer at internal
positions than among fresh-pair winners.

\subsection{Uncertainty at leaves forces fresh pairs}

Fix a transcript. For each output position choose a sign $\sigma_v$
of $\E_{P_T}X_v-1/2$, resolving ties arbitrarily. The loss
\[
 \ell_v=|X_v-1/2|-\sigma_v(X_v-1/2)
\]
is nonnegative. Since output permutes input, $\E\sum_v\ell_v=n/4-\E V_*$.
Call a cherry high if its label is at least $5/8$. Each other cherry
accounts for three distinct labels below $5/8$ including its children.
The expected number of high cherries is at least
$(n+1)/4-5n/24\ge n/24$, since the multiset of all labels is unchanged.

Given the internal labels, the leaves under $Q$ are independent uniforms
up to their respective parent labels. For a leaf of a high cherry, loss
at least $1/8$ occurs when $X_v\le7/16$ for positive sign, or
$X_v\ge9/16$ for negative sign. Either event has conditional probability
at least $1/16$. Write $D_v$ for divergence of the corresponding
conditional leaf marginal under $P_T$ from its reference uniform law.
At the same internal labels its probability under $P_T$ is at least
$1/16-\sqrt{D_v/2}$. By the chain rule and conditional product property,
$\E\sum_{v\ {\rm leaf}}D_v\le nK$. Cauchy--Schwarz therefore gives
\[
 \frac{\E V_*}{n}\le\frac14-\frac1{1536}+\frac18\sqrt{K/2}.
\]
Together with Lemma~\ref{lem:V} this implies
\begin{equation}\label{eq:many}
 A\ge\frac1{256}-\frac32\sqrt{2B}-\frac34\sqrt{K/2}.
\end{equation}

\subsection{How many winners can be leaves?}\label{sec:leafidea}

Mark the larger key of every fresh pair. A transcript specifies the
positions of all marked keys and their paired losers. Suppose $m$ marked
keys are at leaves. Let $E$ be the event that each of these leaves beats
its paired loser. Then $P_T(E)=1$. Condition again on internal labels.
For a marked leaf with value $w$ and parent value $x$, define $y$ to be
the loser's parent value if the loser is a leaf, and the loser's own
value otherwise. Under $Q$ the chance of beating this loser given $w$
is at most $\min(1,w/y)$. This is exact for a leaf loser and bounds
$\one_{w>y}$ for an internal loser. Averaging over $w$ gives at most
$1-y/2$, by increasing $x$ to one. As the pairs are disjoint, the events
involve disjoint sets of leaf variables and are conditionally independent
under $Q$.

The conditional divergence is at least the negative log of the
conditional reference probability of $E$, hence at least $\sum y/2$,
summed over the $m$ marked leaves. Each internal label can supply $y$
at most three times, once for itself and twice for children. There are
$n\epsilon$ labels below $\epsilon$ in expectation. Splitting the sum
at $0<\epsilon<1$ gives
\begin{equation}\label{eq:few}
 \E m/n\le 3\epsilon+2K/\epsilon .
\end{equation}

\subsection{Small internal labels}
For $0<u<1$ let $Z$ count cherries of label below $u$. Under $Q$ the
probability that $r$ specified cherries all have labels below $u$ is
at most $(e^6u^3)^r$. To see this, condition on all strict ancestor
ratios in \eqref{eq:ratio}. A cherry scaled by $z$ has probability at
most $(u/z)^3$ of falling below $u$. Integrating the independent
ancestor ratios thus gives the upper bound
\[
 u^{3r}\prod_{w:\,d_w>0}\frac{s_w}{s_w-3d_w},
\]
where $d_w$ is the number of specified cherries strictly below $w$.
At distance $j\ge1$ above the cherries, $s_w=2^{j+2}-1$,
$d_w\le2^j$ and $3d_w/s_w\le6/7$. Using $-\ln(1-x)\le7x$ on that
interval, the log of the product is at most
$21r\sum_{j\ge1}(2^{j+2}-1)^{-1}\le6r$.

Expanding $e^Z$ as a product of one plus $(e-1)$ times each indicator
and applying \eqref{eq:tilt} yields
\[
 \E Z\le nK+\ln\E_Q e^Z
 \le nK+\frac{n+1}{4}(e-1)e^6u^3 .
\]
In the tree restricted to internal vertices, those of label below $u$
form a forest of full binary trees with $Z$ leaves. There are at most
$2Z$ such vertices. On the other hand, at each fresh-pair node, before
the answer, both labels are independent uniforms. The expected number
of marked keys below $u$ is exactly $nAu^2$, by summing over the reach
probabilities. Discarding all marked leaves and using \eqref{eq:few},
\begin{equation}\label{eq:tiny}
 Au^2\le 3\epsilon+2K/\epsilon+2K+
 \frac{n+1}{2n}(e-1)e^6u^3.
\end{equation}

If $B+K\le10^{-32}$ then \eqref{eq:many} gives $A>1/300$.
Set $u=10^{-6}$ and $\epsilon=10^{-16}$. By $e<3$ and
$(n+1)/(2n)\le2/3$, the right side of \eqref{eq:tiny} is less than
$1.5\cdot10^{-15}$, while its left side exceeds $3\cdot10^{-15}$.
Thus $B+K>10^{-32}$, and \eqref{eq:budget} and Section~\ref{sec:limit}
give $a\ge\gamma+10^{-32}/\ln2$. This proves strictness analytically.

\section{Stronger quantitative estimates}\label{sec:numeric}

The preceding proof used a single extreme threshold $u$. To obtain a
useful constant we instead test the entire range of labels. The tests
below are explicit functions chosen for their certified inequalities.
No optimality property of these functions is needed.

\begin{proposition}\label{prop:bounds}
On every perfect tree of height at least nine,
\begin{align}
 A&\ge 0.210-\tfrac32\sqrt{2B(1-2A)}-10K,\label{eq:A}\\
 K&\ge 0.01868 A.\label{eq:K}
\end{align}
\end{proposition}

\begin{proof}[Deduction of the numerical bound]
For $t=0.0244$, use $\sqrt{2B(1-2A)}\le B/t+t(1-2A)/2$ in
\eqref{eq:A}. The coefficient $1-3t/2$ is positive, so \eqref{eq:K} gives
\[
 0.210-3t/4
 \le\frac{3B}{2t}+
 \left(10+\frac{1-3t/2}{0.01868}\right)K
 \le61.574(B+K).
\]
As $0.1917/61.574>0.00449\cdot0.69315$ and $\ln2<0.69315$,
\eqref{eq:budget} implies $\E N>L_n+0.00449n$. Take the limit on
perfect sizes. Appendix~\ref{sec:constants} verifies the logarithmic
constants in Theorem~\ref{thm:main}.
\end{proof}

\subsection{Reducing arbitrary patterns to levels}\label{sec:holder}
Both estimates require an exponential moment on a perfect subtree
below a parent label $z$. Prescribe a nonnegative function at each
vertex and take the conditional expectation of their product. With
root factor $f$ and child moments $F_L,F_R$, the moment is
\[
 \int_0^z F_L(x)F_R(x)\dd\nu_z(x),\qquad
 \dd\nu_z(x)=f(x)s x^{s-1}\dd x/z^s .
\]
Suppose the child moments are bounded, for every external scale $x$,
by weighted geometric means of the same list of moments $F_j(x)$,
with weights $a_j,b_j$, respectively, independent of $x$. Such a
representation starts trivially at a singleton. Put $w_j=(a_j+b_j)/2$.
By H\"older's inequality,
\begin{equation}\label{eq:holder}
 \int F_L F_R\dd\nu_z\le
 \int\prod_j(F_j^2)^{w_j}\dd\nu_z
 \le\prod_j\left(\int F_j^2\dd\nu_z\right)^{w_j}.
\end{equation}
Zero weights are omitted. Each term on the right duplicates one child
pattern on both sides and keeps the root factor. Induction reduces any
assignment to a geometric mean of assignments constant on each level.
The weights stay independent of $z$. If a vertex carries a mark, the
weighted number of marks is preserved, since each child count doubles
and the two lists of weights are averaged.

\subsection{An upper bound on terminal information about individual keys}

Use the transcript-dependent signs from Section~\ref{sec:analytic}.
With $y=x-1/2$, set
\[
 f_\sigma(x)=(\sigma+1/6)y-|y|/2-3y^2/4-1/16,\qquad
 \lambda=3/5 .
\]
The part beyond $\sigma y$ has integral $-1/4$ on $(0,1)$, independent
of the sign. Its sum has expectation $-n/4$ under the actual output
law because the output is a permutation. We claim, for any fixed signs,
\begin{equation}\label{eq:signed}
 \ln\E_Q\exp\left(\lambda\sum_v f_{\sigma_v}(X_v)\right)
 \le -\lambda(7/200)n .
\end{equation}
Apply \eqref{eq:tilt} at each transcript to this exponential and then
average. We get $\E V_*/n\le 1/4-7/200+K/\lambda$. Comparing with
Lemma~\ref{lem:V} proves \eqref{eq:A}.

To prove \eqref{eq:signed}, consider each of the $(n+1)/512$ disjoint
blocks consisting of the lowest nine levels, with 511 keys each.
Exchanging a negative parent sign with a positive child sign increases
the sum pointwise by twice the label difference. These exchanges
terminate by decreasing the sum of the depths of positive signs.
Every ancestor of a positive sign is then positive within its block.
In \eqref{eq:holder}, a negative root now forces all signs below it
negative. At a positive root we may duplicate any child pattern.
Thus it suffices to bound ten patterns, with the top $j$ levels positive
for $0\le j\le9$. Appendix~\ref{sec:signed} gives, uniformly in $z$,
the block moment bound
$\exp[-\lambda(512\cdot7/200+1/10)]$.
Given the labels above the blocks, these moments multiply.
There is one fewer vertex above the blocks than there are blocks,
and $f_\sigma\le1/10$ everywhere. This proves \eqref{eq:signed}.

\section{A test for the winners}\label{sec:winner}
For $t\ge0$ define $g(t)$ by linear interpolation in Table~\ref{tab:g},
continuing with $0.6$ after the last knot. Put $G(x)=\exp(g(-\ln x))$.
The function is nonmonotone. Its purpose is to give a large mean log
score to a fresh maximum while controlling the exponential moment at
arbitrary positions of a heap.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l*{13}{r}@{}}
\toprule
$10^3t$ &0&50&100&150&200&250&300&400&550&750&1000&1300&1700\\
$10^3g(t)$ &0&0&$-81$&54&95&60&1&$-112$&$-169$&$-103$&65&360&600\\
\bottomrule
\end{tabular}
\caption{Knots of the log score. Both rows are in thousandths.}\label{tab:g}
\end{table}

\begin{lemma}\label{lem:test}
Fix the positions of any collection of disjoint ordered pairs,
marking the first member of each. Let $S$ be the marked internal
positions and $E$ the event that every marked leaf beats its partner.
For height at least nine,
\begin{equation}\label{eq:test}
 \E_Q\left[\one_E\prod_{v\ {\rm marked}}G(X_v)\right]
 \le \exp(0.00084\,|S|).
\end{equation}
\end{lemma}

\begin{proof}[Deduction of \eqref{eq:K} from Lemma~\ref{lem:test}]
For each transcript take the ordered pairs to be the fresh comparisons,
winner first. The event $E$ holds $P_T$-almost surely, so the integrand
is positive under $P_T$ and its $Q$-integral is positive by absolute
continuity. Use it as $W$ in \eqref{eq:tilt}, then average over $T$.
At a fresh-pair node the negative logarithm of the larger label has
the exponential law of rate two. Appendix~\ref{sec:internalgrid} gives
\[
 \int_0^\infty 2e^{-2t}g(t)\dd t>0.01952.
\]
We sum over \emph{all} fresh-pair nodes, weighting by their reach
probabilities. Restricting this calculation to winners destined for
internal positions could bias the expectation. With $\E|S|\le nA$,
we obtain $nK\ge0.01952nA-0.00084nA$, proving \eqref{eq:K}.
\end{proof}

\subsection{Marks at internal positions}\label{sec:internal}
First omit all leaf marks and the indicator. In a height-$h$ subtree
with external log scale $t=-\ln z$, let $F(t)$ denote the conditional
moment of the product over internal marks. A leaf has moment one.
Writing $s=2^{h+1}-1$ and $b\in\{0,1\}$ for the root mark, the
independent ratios in \eqref{eq:ratio} give
\[
 F(t)=\int_0^\infty s e^{-su}e^{b g(t+u)} F_L(t+u)F_R(t+u)\dd u.
\]
For height nine, Appendix~\ref{sec:internalgrid} checks the $2^9$
level patterns. For a pattern with $r$ marks the bound is
\begin{equation}\label{eq:level}
 F(t)\le \exp\left(r(1/10000+5t/8)\right)\quad(t\ge0).
\end{equation}
By \eqref{eq:holder} and preservation of the mean mark count it holds
for every internal pattern of that height.

Condition on the ratios strictly above the disjoint height-nine
subtrees. Use \eqref{eq:level} in each subtree and the knot inequality
$g(t)\le5t/8$ at higher positions. Besides a fixed log cost at most
$|S|/10000$, the exponent is bounded by the sum over higher vertices
$w$ of $(5d_w/8)(-\ln R_w)$, where $d_w$ counts marks at or below $w$.
As $d_w\le(s_w-1)/2$, integrating each term costs at most
\[
 -\ln\left(1-\frac{5d_w}{8s_w}\right)\le\frac{3d_w}{4s_w}
\]
in log moment. Use the chord on $[0,5/16]$ and $\ln(16/11)<3/8$,
the latter by the first five terms of the exponential series.
At each height $\sum_w d_w\le|S|$, and
$\sum_{h\ge10}(2^{h+1}-1)^{-1}<1/1023$ by geometric comparison.
Since $1/10000+3/(4\cdot1023)<0.00084$, this proves \eqref{eq:test}
for internal marks alone.

\section{Winners at leaves}\label{sec:leaves}

We now prove Lemma~\ref{lem:test} in full. Define the envelope
\[
 H_0(x)=\min\{1.823,\max\{0.393/x,\min\{1.1,1/x\}\}\}.
\]
It is nonincreasing, is at least one, and $xH_0(x)$ is nondecreasing.
It dominates $G$. Indeed $g(t)\le0.6$, and up to $t=1.03$ we have
$g(t)\le\min(0.095,t)$. Beyond this point $g(t)-t$ is nonincreasing
from $-0.9355$. Use $e^{0.6}<1.823$, $e^{0.095}<1.1$ and
$e^{-0.9355}<0.393$.

Use $x,y$ as in Section~\ref{sec:leafidea} for a marked leaf. Its
conditional expected factor including the required victory is at most
\begin{equation}\label{eq:leaf}
 \frac1x\int_0^x H_0(w)\min(1,w/y)\dd w\le 0.7y^{-1/3}
 \qquad (0<x,y\le1).
\end{equation}
Appendix~\ref{sec:leafgrid} verifies the second inequality. Conditional
independence of the leaf variables in disjoint pairs allows us to
multiply the bounds, even if some of the internal labels coincide
as scale parameters.

\subsection{Distributing the powers}
Regard each factor $0.7y^{-1/3}$ as one unit of charge at the internal
position with label $y$. Divide that unit equally among the cherries
at or below this position. Every such label is at most $y$, so replacing
the factor by the geometric mean of the corresponding cherry factors
can only increase it. A cherry receives at most two units from its
leaves, one from itself and $\sum_{j\ge1}2^{-j}=1$ from its strict
ancestors. The resulting bound on the left side of \eqref{eq:test} is
\begin{equation}\label{eq:charged}
 \E_Q\left[\prod_{v\in S}G(X_v)
 \prod_{v\ {\rm cherry}}(0.7X_v^{-1/3})^{d_v}\right],
 \qquad 0\le d_v\le4 .
\end{equation}

At a cherry, interpolate its charge between zero and four by H\"older
with weights $1-d_v/4,d_v/4$, retaining its mark in both terms.
At each higher root apply \eqref{eq:holder} to the lists of patterns
already obtained, duplicating a child pattern with all its charges
and marks. Thus the moment is bounded by a geometric mean of moments
with whole levels marked and a common charge of either zero or four at
\emph{every} cherry. The mean mark count remains $|S|$. Zero charge
is covered by Section~\ref{sec:internal}. We show that with four charges
the moment is at most one regardless of the marks. This suffices for
\eqref{eq:test} since all mark counts are nonnegative.

\subsection{Four charges at every cherry}
Replace all internal factors by $H_0$, inserting it also at unmarked
internal vertices. For height $h\ge1$ let $c=2^{h-1}$ be the number of
cherries, and $s=4c-1$. With external scale $z$, write this conditional
moment as $(0.7)^{4c}z^{-4c/3}J_h(z)$. From \eqref{eq:ratio},
\begin{equation}\label{eq:loaded}
 J_h(z)=s\int_0^1 r^{s-1-4c/3} H_0(zr)J_{h-1}(zr)^2\dd r,
 \qquad J_0=1 .
\end{equation}
For $h=1$ the power comes from the root and for $h>1$ from the two
child subtrees. The functions are nonincreasing and bounded by
induction, since $H_0$ is bounded and $s-4c/3>0$. In particular the
moments used for interpolation are finite at every positive scale.
Appendix~\ref{sec:fullgrid} verifies
\begin{equation}\label{eq:full}
 6(0.7)^{1024}J_9(1)<1.
\end{equation}

For taller trees first set the ratios above the height-nine blocks
to one. The higher internal factors are then one and the independent
blocks each contribute less than $1/6$. Restore the higher ratios.
Since $H_0(rx)\le H_0(x)/r$, a ratio $R$ at height $h\ge10$ costs
a factor at most $R^{-b_h}$, where
$b_h=(2^h-1)+(4/3)2^{h-1}$. This counts all internal factors and
cherry powers below and including that vertex. The expectation is
$s/(s-b_h)<6$. There are fewer higher vertices than blocks.
This proves the full-charge bound, completing Lemma~\ref{lem:test},
Proposition~\ref{prop:bounds} and Theorem~\ref{thm:main}.

\section{Scope}
The first comparison of two untouched keys is exactly fair. Its cost
in this proof is indirect. The key that wins it has a known marginal
law and must eventually occupy some position in a certified heap.
The joint moment bound allows the position to be chosen adaptively.
The analytic proof uses only the lower tail of the winning label.
The numerical proof also uses intermediate ranks. Whether these
constraints or different ones can yield $a\ge1.37$ remains open here.

\appendix
\section{Finite verification by rational bounds}\label{sec:cert}

This appendix specifies the computations without a dependency on an
external program. All terminating decimals in the inequalities are
exact rationals. Write $\lfloor x\rfloor_U=\lfloor Ux\rfloor/U$ and
$\lceil x\rceil_U=\lceil Ux\rceil/U$. All products and divisions are
exact before the indicated rounding. The following checks use separate
scales $U$ to limit integer lengths.

\subsection{Signed moments on 511 keys}\label{sec:signed}
Let $D=2048$, $U=2^{80}$ and use cells $((i-1)/D,i/D]$,
$1\le i\le D$. To bound $e^t$ from below initialize
$l=\lfloor1+t/2^{20}\rfloor_U$, positive for the arguments here,
and replace $l$ by $\lfloor l^2\rfloor_U$ twenty times. Denote the
result by $l(t)$. This is a lower bound since $1+x\le e^x$.

For each sign and cell maximize $f_\sigma$ on the closed cell by
clamping the peak in centered coordinates, $4/9$ for plus or $-2/9$
for minus, to $[(i-1)/D-1/2,i/D-1/2]$. For maximum $f$ use the upper weight
$w_i=\lceil1/l(-\lambda f)\rceil_U$. Starting with the empty pattern
whose cell bounds are all one, grow one level at a time. At level
count $k=1,\ldots,9$, put $s=2^k-1$. Prepend a negative root to the
all-negative pattern only, and a positive root to each previous
pattern. For child bounds $b_i$ the new endpoint bounds are
\[
 p_i=\left\lceil
 \frac{\sum_{j=1}^i w_j b_j^2(j^s-(j-1)^s)}{i^s}
 \right\rceil_U.
\]
Store $\max(p_{i-1},p_i)$ for the new cell with $p_0=0$. Indeed the
integral of the step majorant is affine in $z^{-s}$ on each cell and
constant on the first. The largest stored bound among the ten rows,
and the lower bound on the target, satisfy
\[
 \frac{23266482805690579544}{2^{80}}<
 \frac{24365958837001781526}{2^{80}}=
 l\bigl(-\lambda(512\cdot7/200+1/10)\bigr).
\]

\subsection{Internal moments on 1,023 keys}\label{sec:internalgrid}
Use $U=2^{72}$. For $0\le t\le4$ enclose $e^t$ by the Taylor sum
through degree 27 rounded down and that sum plus its last term rounded
up. The omitted tail is at most $1/6$ of the last term by a geometric
bound. For negative arguments invert the opposite endpoints with
outward rounding. These bounds also verify the three exponential
comparisons for $H_0$ in Section~\ref{sec:leaves}.

Integration by parts using $g(0)=0$ gives the fresh winner expectation
as $\sum w(e^{-2a}-e^{-2b})/2$ over successive knots $a,b$ with slope
$w$. Use the lower endpoint for the difference if $w\ge0$, the upper
otherwise. The sum exceeds $0.01952$.

Set $D=4000$, $t_i=i/D$ for $0\le i\le6800$. The final cell starts at
$1.7$ and extends to infinity. On every earlier cell take an upper
bound $W_i$ on $\exp(g)$ from the larger endpoint score. Specifically,
at the first cell of each linear piece use the upper exponential
bound for the larger score. Advance by multiplying by the upper
bound for $\exp(w/D)$ and rounding up at each step, restarting at
every knot. Use the upper bound for $e^{0.6}$ on the final cell.

Begin at height zero with row $b_i=1$ and mark count $r=0$. At height
$h=1,\ldots,9$, for each preceding row and each root bit $d=0,1$,
replace the count by $2r+d$ and compute
\[
 V_i=\lceil W_i^d b_i^2\rceil_U,\qquad s=2^{h+1}-1,\qquad
 q=e^{-s/D}.
\]
Start at $i=6800$ with $p_i=V_i$. Work backwards using
\[
 p_i=\lceil(1-q_*)V_i+q_*p_{i+1}\rceil_U,
\]
where $q_*$ is the upper bound on $q$ if $p_{i+1}>V_i$, the lower
otherwise. Store $\max(p_i,p_{i+1})$ on finite cells and $p_{6800}$
on the last. The recurrence splits the exponential increment at the
next endpoint. Starting inside the cell changes the chance of reaching
that endpoint from $q$ towards one. Hence the endpoint maximum bounds
the whole cell. Beyond the final knot all scores are constant.

For each height-nine row of count $r$, compare its entries from left
to right with $v_0$ the lower exponential bound for $\exp(r/10000)$
and $v_{i+1}=\lfloor v_i l\rfloor_U$, where $l$ bounds
$\exp(5r/(8D))$ from below by the same Taylor procedure. The target
in \eqref{eq:level} is nondecreasing. In all $512$ rows each entry is
at most $v_i$, including the last cell. This is $512\cdot6801$
integer comparisons after rescaling.

\subsection{Integrating a single marked leaf}\label{sec:leafgrid}
For $y\le1/20$, use $H_0\le1.823$ and $1.823^3<20(0.7)^3$.
Otherwise set $D=2048$, $U=10^8$ and choose $j$ with
$j/D\le y\le(j+1)/D$, $j<D$. Replace $y$ in the integral in
\eqref{eq:leaf} by $j/D$ and bound its outside multiplier $y^{1/3}$
by $((j+1)/D)^{1/3}$. Up to $x=j/D$ the average increases since
$wH_0(w)$ is nondecreasing. For $x\ge j/D$ use an upper step function
for $H_0$ on the entire interval. The new average is affine in $1/x$
on each cell above $j/D$, so endpoints suffice.

To evaluate the envelope with an upper bound $v$ on $1/x$, use
\[
 H_U(v)=\min\{\lceil1.823\rceil_U,
 \max\{\lceil0.393v\rceil_U,\min\{\lceil1.1\rceil_U,v\}\}\}.
\]
For cells $i=1,\ldots,D$ use $h_1=H_U(10)$ and
$h_i=H_U(\lceil D/(i-1)\rceil_U)$ for $i>1$.
The first cell is covered since $H_U(10)$ already attains the cap.
Set $M_i=\sum_{k\le i} h_k$ and $J_i=\sum_{k\le i}(2k-1)h_k$.
The two sums integrate the step function against one and against $w$
after division by $D$ and $2D^2$, respectively. Cubing the desired
bound gives the following finite check, valid for every indicated pair.
\[
 (j+1)\big[10(J_j+2j(M_i-M_j))\big]^3\le D(14ji)^3,
 \qquad \lfloor D/20\rfloor\le j<D,\quad j\le i\le D.
\]

\subsection{The moment with four charges}\label{sec:fullgrid}
Let $U=2^{64}$, $p=8191/8192$ and $z_i=p^{3i}$. Start with
$l_0=v_0=1$ and iterate
$l_{i+1}=\lfloor l_i/p^3\rfloor_U$,
$v_{i+1}=\lceil v_i/p^3\rceil_U$ until the first $I$ with $l_I\ge5$.
These enclose $1/z_i$. Below $z_I$, the envelope and each $J_h$ are
constant, by \eqref{eq:loaded}. Initialize $b_i=1$ for $0\le i\le I$.
For each height $h=1,\ldots,9$, with $s,c$ as in \eqref{eq:loaded},
put $k=3s-4c$, $q=\lceil p^k\rceil_U$ and
\[
 m_i=\left\lceil \frac{3s}{k}H_U(v_i)b_i^2\right\rceil_U .
\]
Set $b'_I=m_I$. In descending order of $i$ from $I-1$ to zero,
check that $b'_{i+1}\ge m_{i+1}$ and compute
\[
 b'_i=\lceil(1-q)m_{i+1}+q b'_{i+1}\rceil_U.
\]
Replace $b$ by $b'$. Indeed, on $p^3\le r\le1$ in \eqref{eq:loaded}
the smaller endpoint bounds the decreasing multiplier. The rest
rescales to $p^kJ_h(z_{i+1})$. The checked inequality permits rounding
$p^k$ up. The final integer comparison is $6b_0\,7^{1024}<10^{1024}$,
giving \eqref{eq:full}.

\clearpage
\subsection{Logarithmic constants}\label{sec:constants}
The series for $2\operatorname{arctanh}(1/3)$ gives
\[
 l=\sum_{i=0}^{17}\frac{2}{(2i+1)3^{2i+1}}<\ln2
 <l+\frac{9}{4\cdot3^{37}}<0.69315 .
\]
For $z_j=2^{-j}$, the logarithmic series and a geometric bound on its
tail give the rational comparison
\[
 \gamma>
 \sum_{j=2}^{47}z_j\left[
 j-\frac1l\left(\sum_{r=1}^{24}\frac{z_j^r}{r}
             +\frac{z_j^{25}}{25(1-z_j)}\right)\right]
 >1.3644364843 .
\]
The omitted terms of the defining sum for $\gamma$ are positive
apart from the zero term at $j=1$.

\paragraph{AI assistance.}
OpenAI Codex generated proof arguments, manuscript text and computational
checks, and assisted with literature searches and internal audits.

\end{document}